\PassOptionsToPackage{biblatex=false}{yurie}
\documentclass[12pt]{article}

\usepackage{yurie}
\usepackage{yurie-math}
\usepackage{yurie-thm}

\numberwithin{equation}{section}

\allowdisplaybreaks

\newcommand{\paperAcknowledgement}{%
    \section*{Acknowledgements}%
    \addcontentsline{toc}{section}{Acknowledgements}%
    We made extensive use of AI in developing the arguments and proofs, generating the Lean 4 code, and preparing this manuscript.\par
    \global\let\paperAcknowledgement\relax
}
\let\paperAppendix\appendix
\renewcommand{\appendix}{\paperAcknowledgement\clearpage\paperAppendix}

\begin{document}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\begin{titlepage}

    \title{From the 3D Lattice Ising Model to the Ising CFT\\[1ex]
    II. A Unique Conformal Field Theory}

    \author{Chi-Ming Chang$^{a,b,1}$, Reiko Liu$^{d,2}$, Wen-Jie Ma$^{c,d,3}$, Fengjun Xu$^{b,4}$}

    \date{}

    \maketitle\thispagestyle{empty}

    \affiliation{a}{Yau Mathematical Sciences Center (YMSC), Tsinghua University, Beijing, China}
    \affiliation{b}{Beijing Institute of Mathematical Sciences and Applications (BIMSA), Beijing 101408, China}
    \affiliation{c}{Fudan Center for Mathematics and Interdisciplinary Study, Fudan University, Shanghai 200438, China}
    \affiliation{d}{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai 200433, China}

    \email{${}^{1}$cmchang@tsinghua.edu.cn, ${}^{2}$reiko.antoneva@foxmail.com}
    \email{${}^{3}$wenjie.ma@simis.cn, ${}^{4}$xufengjun321@gmail.com}

    \vfill

    \begin{abstract}
We prove that the critical magnetization field of the nearest-neighbor Ising model on $\mathbb{Z}^3$ has a unique nonzero scaling limit up to a positive constant.
With the two-point normalization fixed, the field converges through all lattice spacings to a non-Gaussian conformal field.
The proof is formalized in Lean~4.
    \end{abstract}
    % The title page is unnumbered. Reserve the page.1 anchor for the contents.
\hypersetup{pageanchor=false}
\begingroup
    \centering
    \setlength{\parskip}{0pt}
    \includegraphics[width=0.58\linewidth]{dag.png}\par
    \medskip
    \footnotesize
    \textit{Dependency graph of the \href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/tree/c6e1f7be8cc6c3e3e78f2864a0c43206d8cff80b}{Ising project in Lean~4} (about 1.2 million lines of code).}\par
\endgroup
    \vfill

\end{titlepage}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\begingroup
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\newpage

\section{Introduction}\label{sec:introduction}

We prove that the critical magnetization field of the nearest-neighbor Ising model on $\mathbb{Z}^3$ converges to a unique non-Gaussian conformal field, up to the choice of field units.
The limit is taken through all positive lattice spacings.
The choice of units can be made in the continuum by requiring
\begin{equation}\label{eq:unit}
    \langle\Phi(x)\Phi(y)\rangle=|x-y|^{-2\Delta},\qquad x\ne y .
\end{equation}
In these units the limiting law, its scaling dimension $\Delta$ and the Wightman distributions reconstructed from it are unique.

There are two limits in this question.
First let a box with free boundary conditions exhaust the cubic lattice at the critical inverse temperature.
Continuity of the spontaneous magnetization gives uniqueness of the critical Gibbs state \cite{Aizenman2015}.
Next take this infinite-volume state and observe its magnetization on successively larger length scales.
A priori, two sequences of magnifications could give different laws even after the variance of one fixed average has been set equal to one.
The second uniqueness question concerns these laws.

In Part~I \cite{PartI} we obtained a nonzero subsequential scaling limit and proved a result about \emph{every} nonzero weak limit.
Each such limit has a strictly negative connected four-point function on nonzero nonnegative Schwartz tests.
Its Schwinger distributions satisfy the Osterwalder--Schrader axioms and the growth condition of OS~II \cite{Osterwalder1973,Osterwalder1975}, and its reconstructed Wightman four-point function fails Wick factorization.
Nihilist Narwhal \cite[Theorems~1 and~2]{Narwhal2026} also proposes a fourth-cumulant bound at every sufficiently large scale that implies non-Gaussianity of every nonzero subsequential limit.
These results describe each limiting law separately.
The main step here is to compare the laws themselves over arbitrarily long intervals of scales.

In two dimensions Camia, Garban and Newman proved convergence and conformal covariance of the critical magnetization field \cite{Camia2015}.
In three dimensions Qiu proved rotational invariance of subsequential two-point limits for a class of cubic models \cite{Qiu2026}.
For an interacting field the two-point function leaves much of the law undetermined.
Even after the dilation law of the full field has been established, it remains to pass from a constant magnification to one that varies in space.
Delamotte, Tissier and Wschebor studied this step by the renormalization group \cite{Delamotte2016}, and Meneses and collaborators tested the possible obstruction from a virial current in simulations \cite{Meneses2019}.
We derive the transformation law from the response of magnetic observations to a deformation of their supports.

A four-spin experiment illustrates the distinction.
Let $K_n$ denote the continuum spin correlations at distinct points and put $C_{ij}=K_2(x_i,x_j)$.
Consider the dimensionless quantity studied in \cite{Rychkov2017},
\begin{equation}\label{eq:tetrahedron}
    Q(x_1,x_2,x_3,x_4)=
    \frac{K_4(x_1,x_2,x_3,x_4)}
    {C_{12}C_{34}+C_{13}C_{24}+C_{14}C_{23}} .
\end{equation}
Hold the base of a regular tetrahedron fixed and move the apex halfway towards the center of the base.
The new tetrahedron has a different shape, yet $Q$ is unchanged.
Indeed, inversion in the sphere through the base vertices and centered at their centroid fixes the base.
For edge length $d$, the squared radius of this sphere is $d^2/3$ and the squared altitude is $2d^2/3$.
Thus the inversion halves the altitude.
Every term in \eqref{eq:tetrahedron} contains each vertex once, so the four local scale factors cancel.

The proof uses conformal covariance twice.
First we establish it for any subsequential limit already invariant under changes of scale in variance units.
Such limits occur in the equality case of an entropy estimate on a lattice plane.
Their conformal structure supplies a positive pairing that controls the motion of the lattice laws near them.
We use this control to prove convergence, then apply the same covariance argument to the full limit.

We completed our proof and its Lean~4 formalization on 15~December~2026.
Only afterwards did we learn of Huang's independent construction~\cite{HuangCFT}, dated the same day and posted on Hexagon on 16~December.
Our proof follows a different route (see Section~\ref{sec:comparison}).

\section{Statement}\label{sec:statement}

\subsection{The critical Ising model}\label{sec:model}

In the box $Q_L=[-L,L]^3\cap\mathbb{Z}^3$ the spins take values $\sigma_x\in\{-1,1\}$.
Their Gibbs weight is proportional to $\exp(\beta\sum_{\langle x,y\rangle}\sigma_x\sigma_y)$.
Each internal nearest-neighbor bond occurs once.
For plus boundary conditions we also count bonds crossing the boundary, with exterior spins set equal to $+1$.
The coupling is isotropic and the external field is zero.
We use the critical inverse temperature
\begin{equation}\label{eq:critical}
   \beta_c=\inf\bigl\{\beta\geq0:
    \lim_{L\to\infty}\langle\sigma_0\rangle^+_{Q_L,\beta}
    \text{ exists and is positive}\bigr\}.
\end{equation}
A critical free state $\nu$ is a probability law whose finite cylinder probabilities are the infinite-volume limits of the free-box probabilities at $\beta_c$.

Write $\mathcal{S}_{\mathbb R}=\mathcal{S}(\mathbb{R}^3,\mathbb{R})$ and equip its dual with the strong topology and the Borel $\sigma$-algebra.
We denote weak convergence of probability laws on this dual by $\Rightarrow$.
For lattice spacing $a>0$ and a deterministic function $z\colon(0,\infty)\to(0,\infty)$, set
\begin{equation}\label{eq:field}
    M_a(f)=a^3\sum_{x\in\mathbb{Z}^3}\sigma_x f(ax),
    \qquad X_a=z(a)M_a,\qquad f\in\mathcal{S}_{\mathbb R}.
\end{equation}
For a field $\Phi$ of law $\mu$, let $D_c\mu$ be the law of $c\Phi$.
A nonzero law is one different from the point mass at the zero distribution.

\subsection{Normalization and covariance}\label{sec:normalization}

A field has scaling dimension $\Delta$ if, for every $r>0$ and every finite family of real Schwartz functions,
\begin{equation}\label{eq:dilation}
    \bigl(\Phi(f_i(r\,\cdot))\bigr)_{i=1}^n
    \overset{\mathrm{law}}{=}
    \bigl(r^{\Delta-3}\Phi(f_i)\bigr)_{i=1}^n .
\end{equation}
We use $K_n$ for the smooth density of the $n$-point moment distribution on the open set of pairwise distinct points.
Thus integration against $K_n$ gives the moment distribution on any joint test compactly supported in that open set.
The conformal covariance conditions, for $Q\in O(3)$, $b\in\mathbb{R}^3$, $r>0$ and $I(x)=x/|x|^2$, are
\begin{align}
 K_n(rQx_1+b,\ldots,rQx_n+b)
   &=r^{-n\Delta}K_n(x_1,\ldots,x_n),\label{eq:similarity}\\
 K_n(Ix_1,\ldots,Ix_n)
   &=\left(\prod_{i=1}^n |x_i|^{2\Delta}\right)K_n(x_1,\ldots,x_n).
   \label{eq:inversion}
\end{align}
In \eqref{eq:inversion} all the $x_i$ are nonzero.
Similarities and inversion generate the conformal transformations of compactified Euclidean space.

We use the reconstruction convention of \cite[Sec.~2.4]{PartI}.
The mixed moments of the field are represented on product tests by Euclidean-invariant tempered distributions on all configurations.
Their restrictions to tests flat at the coincidence diagonals form a Schwinger family satisfying the Osterwalder--Schrader axioms with the OS~II growth bound.
The one-field reflected form is strictly positive on some compactly supported positive-time test.
Wick rotation determines a unique family $W=(W_n)_{n\geq 0}$ of Wightman distributions with the stated linear growth bound, $W_1=0$ and $W_2\neq0$.
We regard the reconstructed theory here through its Wightman distributions.

\subsection{The unique limit}\label{sec:unique}

\begin{theorem}[Unique conformal scaling limit]\label{thm:unique}
For every critical free state $\nu$ there exist a positive deterministic normalization $z$, a field law $\mu$, a family $W$ of Wightman distributions in $2+1$ dimensions and a real number $\Delta$ with the following properties.
Write $\Phi$ for a field of law $\mu$.
\begin{enumerate}
\item \emph{Full convergence.}
As $a\downarrow0$ through all positive real values, $X_a\Rightarrow\mu$.
For every $n$ and all $f_1,\ldots,f_n\in\mathcal{S}_{\mathbb R}$, the products below are integrable in the limit and for all sufficiently small $a$, and
\begin{equation}\label{eq:moments}
    \lim_{a\downarrow0}\mathbb{E}_{\nu}\prod_{i=1}^n X_a(f_i)
    =\mathbb{E}_{\mu}\prod_{i=1}^n\Phi(f_i).
\end{equation}

\item \emph{Non-Gaussian quantum field.}
The field is centered, $\mu\ne\delta_0$, and $W$ is its Wightman reconstruction.
Some real Schwartz smearing has a non-Gaussian law.
For every quartet of nonzero nonnegative real Schwartz functions,
\begin{equation}\label{eq:cumulant}
    \mathbb{E}_{\mu}\prod_{i=1}^4\Phi(f_i)
    -\sum_{\{ij,kl\}}
    \mathbb{E}_{\mu}[\Phi(f_i)\Phi(f_j)]\,
    \mathbb{E}_{\mu}[\Phi(f_k)\Phi(f_l)]<0 ,
\end{equation}
where the sum runs over the three pairings.
The truncated Wightman four-point distribution is nonzero.

\item \emph{Conformal covariance.}
The field obeys \eqref{eq:dilation}.
In every degree the separated correlations have smooth densities satisfying \eqref{eq:similarity} and \eqref{eq:inversion} with this same $\Delta$.
The two-point function has the unit coefficient in \eqref{eq:unit}.

\item \emph{Classification of all nonzero weak limits.}
Let $a_j>0$ tend to zero and let $w$ be any positive deterministic normalization.
Suppose only that $w(a_j)M_{a_j}\Rightarrow\eta\ne\delta_0$.
There is a unique $c>0$ such that $\eta=D_c\mu$, and along the given sequence
\begin{equation}\label{eq:ratio}
    \lim_{j\to\infty}\frac{w(a_j)}{z(a_j)}=c .
\end{equation}
The only scaling dimension of $\eta$ is $\Delta$.
It admits a Wightman reconstruction, and every such reconstruction $\widetilde W$ satisfies
\begin{equation}\label{eq:w-rescale}
    \widetilde W_n(F)=c^n W_n(F)
\end{equation}
for every $n$ and every joint Schwartz test $F$.
\end{enumerate}
\end{theorem}

Consequently the triple $(\mu,\Delta,W)$ in unit two-point normalization is unique.
Indeed, two choices have two-point coefficients related by $1=c^2$, and $c$ is positive.
The lattice function $z$ can still be multiplied by any positive function tending to one.
In particular \eqref{eq:unit} specifies the continuum units without prescribing a pure power of $a$ on the lattice.

\subsection{Lean formulation}\label{sec:lean}

In the Lean~4 \href{https://github.com/TheoryLandscape/three-dimensional-ising-model/blob/617ae04d382f30973fb78be89505f12143cf7a9d/QFTModel/Ising3D/QuantumFieldTheory/ScaleAndConformalCovariance/Challenge.lean}{statement}
and \href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/7d14b66c2bc91ebcd5ba5d7d6dc376e5452d0fc2/UniqueCFT/Comparator/Unique.lean}{proof}
of Theorem~\ref{thm:unique}, a single choice of $(z,\mu,W,\Delta)$ satisfies all four conclusions.
Here \texttt{R} denotes the Wightman family $W$ in $2+1$ dimensions.
The filter in \texttt{IsFieldLimit} takes $a$ to zero through all positive lattice spacings.

\begingroup
\footnotesize
\def\leanglyph#1#2{\expandafter\def\csname u8:\detokenize{#1}\endcsname{\ensuremath{#2}}}
\leanglyph{ν}{\nu}\leanglyph{∃}{\exists}\leanglyph{ℝ}{\mathbb{R}}\leanglyph{→}{\to}
\leanglyph{μ}{\mu}\leanglyph{Δ}{\Delta}\leanglyph{𝓝}{\mathcal{N}}\leanglyph{∧}{\wedge}
\begin{verbatim}
theorem exists_unique_cft_limit (ν : CriticalState) :
    ∃ (z : ℝ → NormalizationFactor) (μ : FieldLaw) (R : WightmanFamily 2) (Δ : ℝ),
      IsFieldLimit ν (𝓝[>] 0) id z μ ∧ IsNonGaussianQuantumField μ R ∧
      IsNormalizedConformalField μ Δ ∧ ClassifiesNonzeroLimits ν z μ R Δ := by
  exact UniqueCFT.unique_cft_limit ν
\end{verbatim}
\endgroup

\section{Sketch}\label{sec:sketch}

Fix a nonzero nonnegative smooth function $p$, invariant under the symmetries of the cube and supported strictly inside the ball of radius $1/2$.
Our intermediate field has variance one at $p$.
We return to the normalization \eqref{eq:unit} only at the end.

Equality in the plane entropy comparison of Sections~\ref{sec:entropy} and~\ref{sec:equality} singles out a set $\mathcal E$ of subsequential laws invariant under dilations in variance units.
We do not know a priori that these laws are isolated.
Even if the change in the law under each fixed dilation tends to zero, the law could still drift along $\mathcal E$ over increasingly long intervals of scales.

The \href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/7d14b66c2bc91ebcd5ba5d7d6dc376e5452d0fc2/UniqueCFT/Model/UniqueLimit.lean}{formal proof}
reduces convergence to the following local assertion.
For every nonempty $\mathcal A\subseteq\mathcal E$ there exist $P\in\mathcal A$ and a neighborhood $V$ of $P$ with the following property.
Consider intervals $[a_j,b_j]$ of logarithmic scale with $a_j\to\infty$ throughout which the law stays in $V$.
If the laws at the left and right endpoints converge to limits in $\mathcal A$, the two limits coincide.
Sections~\ref{sec:chart} and~\ref{sec:length} establish this assertion using a positive pairing and analyticity.

\begingroup
\footnotesize
\def\leanglyph#1#2{\expandafter\def\csname u8:\detokenize{#1}\endcsname{\ensuremath{#2}}}
\leanglyph{ν}{\nu}\leanglyph{⟨}{\langle}\leanglyph{⟩}{\rangle}
\begin{verbatim}
theorem unique_cft_limit (ν : CriticalState) : HasUniqueCFTLimit ν := by
  obtain ⟨p,r,hr,hp,hD⟩ := Cube.action.exists_test
  obtain ⟨s,hf,Q,_,he⟩ := plane_endpoint ν p
  apply s.hereditary_cft Q hf _ he
  have hs := hf.stable (ν := ν) equalitySet_subset_clusterSet
  apply Report.Radial.cube_hereditary hD hr hp hs equalitySet_subset_clusterSet
  intro P n w a D V C x _ L hu
  obtain ⟨B,hB⟩ := L.relative hu
  exact L.germ.weak_control hB L.analytic
\end{verbatim}
\endgroup

\subsection{The orbit of the magnetization field}\label{sec:orbit}

Write
\begin{equation}\label{eq:orbit}
    s_a(p)=\|M_a(p)\|_{L^2(\nu)},\qquad
    Y_t=\operatorname{Law}\!\left(\frac{M_a}{s_a(p)}\right),
    \qquad a=e^{-t}.
\end{equation}
All statements about this orbit concern sufficiently large $t$.
The estimates of Part~I give tightness and uniform integrability of products of smeared fields of every fixed degree.
Thus every sequence $t_j\to\infty$ has a subsequence on which $Y_{t_j}$ converges weakly and in all mixed moments.
We call a limiting law a tangent.
It has variance one at $p$ and hence is nonzero.
Theorems~2.4 and 2.9 of \cite{PartI} give its reconstruction and the assertions of non-Gaussianity in Theorem~\ref{thm:unique}.
To work with distances, one records a countable determining family of Schwartz evaluations and metrizes weak convergence of their joint law.
On the tight family this detects exactly the same convergent sequences.
We write $d$ for this metric and keep the notation $Y_t$ for the corresponding point.

For $f_r(x)=f(rx)$ one has $M_{ra}(f)=r^3 M_a(f_r)$.
If $Y_{t_j}\to P$ and $r_j\to r>0$, this identity gives
\begin{equation}\label{eq:transport}
    Y_{t_j-\log r_j}\ \longrightarrow\ \mathcal{D}_r P,\qquad
    (\mathcal{D}_r\Psi)(f)=\frac{\Psi(f_r)}{\|\Psi(p_r)\|_2},
    \qquad \Psi\sim P .
\end{equation}
Here $\mathcal{D}_r P$ denotes the law of the field on the right.
The denominator is positive by the two-point comparison for nonzero nonnegative tests.
Convergence with moving $r_j$ follows by convergence in Schwartz space and the uniform moment estimates.
The normalizing factors cancel in a composition, so $\mathcal{D}_r\mathcal{D}_s=\mathcal{D}_{rs}$.

Call $P$ fixed if $\mathcal{D}_rP=P$ for every $r>0$.
At a fixed law, $r\mapsto\|\Psi(p_r)\|_2$ is continuous, positive and multiplicative.
It equals $r^{\Delta-3}$ for a unique $\Delta$, giving \eqref{eq:dilation}.
A second consequence of \eqref{eq:transport} will be used repeatedly.
If $Y_{t_j}\to P$ with $P$ fixed, then $Y_{t_j+u_j}\to P$ for every bounded sequence $(u_j)$.
Indeed every subsequence of the multipliers $e^{-u_j}$ has a convergent further subsequence in $(0,\infty)$.

\subsection{From a fixed law to conformal covariance}\label{sec:fixed}

This part of the argument is local to one tangent.
We keep the sequence realizing $P$ throughout.
The mixed moments, Euclidean invariance and positive-energy reconstruction give smooth kernels on separated configurations.
For example, rotate a configuration so that its time coordinates are distinct.
The ordered Euclidean correlations then have positive time gaps, and the spectral condition gives analyticity in a neighborhood of the configuration.
Such neighborhoods cover the complement of the diagonals.

\paragraph{The two strict exponents.}
For a fixed law the covariance at separation $r$ is $K_2(0,re_1)=A r^{-2\Delta}$, with $A>0$.
Two estimates used in the proof give
\begin{equation}\label{eq:dimension}
     \tfrac12<\Delta<\tfrac34 .
\end{equation}
To see the upper bound, write $G(x)=\mathbb E_\nu[\sigma_0\sigma_x]$, $\chi_R=\sum_{Q_R}G$, $B_R=\sum_{Q_R}G^2$.
For comparison, Shmalo \cite[Theorems~1 and~16]{Shmalo2026} obtains the lattice bounds
$c(1+|x|)^{-3/2}\leq G(x)\leq C(1+|x|)^{-1-\varepsilon}$ for some $\varepsilon>0$, without assuming a decay exponent exists.
The strict upper bound on $\Delta$ here follows from a comparison of $G$ at two scales.
The bubble bound of \cite[Theorem~2.11]{PartI} and the axial comparison \cite{Messager1977} give
\begin{equation}\label{eq:bubble}
     B_R\ \lesssim\ \chi_R^2/R^3
        \ \asymp\ R^3G(Re_1)^2 \qquad (R\in\mathbb N,\ R\geq1).
\end{equation}
A shell of fixed relative width contributes at least a fixed fraction of $R^3G(Re_1)^2$.
Consequently $B_{2R}\geq(1+\epsilon)B_R$ for some $\epsilon>0$.
Iteration and \eqref{eq:bubble} give a lower bound on $G(Se_1)/G(Re_1)$ by a constant times $(S/R)^{-\gamma}$ for $S\ge R$, with $\gamma<3/2$.
One passes to the radial kernel by squeezing an axial spin correlation between correlations of pairs of small balls at slightly smaller and larger separations.
It follows that $2\Delta\leq\gamma$.

For the other endpoint, the positive spectral representation in three Euclidean dimensions makes $rK_2(0,re_1)$ nonincreasing.
Equality of the exponent to $1/2$ would give the Newtonian kernel $A/|x-y|$.
Smear the Laplacian of the field on one side of a reflection plane.
Its reflected norm vanishes since the two supports are separated and the covariance is harmonic there.
Reflection positivity makes its pairing with a product of three fields on the other side vanish.
Analytic continuation gives harmonicity of the fourth moment in the moving point away from the three fixed ones.
Each Wick product is harmonic there as well.

Let $D$ be the sum of the Wick products minus the fourth moment.
The correlation inequalities \cite{PartI,Lebowitz1974} give $0\leq D\leq 2C_{ij}C_{kl}$ for each pairing.
Near each of the three possible singularities choose a pairing that couples the moving point to a different point.
This bounds $D$ there, so all three singularities are removable.
At infinity $D$ tends to zero.
The resulting entire harmonic function vanishes, contradicting \eqref{eq:cumulant} on separated nonnegative tests.
This excludes the lower endpoint.

\paragraph{The infinitesimal transformation.}
For a coordinate unit vector $e$, put
\begin{align}
 D_b(x)&=1-2b\cdot x+|b|^2|x|^2,\qquad
 g_b(x)=\frac{x-|x|^2b}{D_b(x)},\label{eq:special}\\
 f_h(x)&=f(g_{-he}(x))D_{-he}(x)^{\Delta-3}.\label{eq:pull}
\end{align}
For $f$ of compact support and $h$ sufficiently small the transformed tests have common compact support.
Set $F(h)=\mathbb E_P\cos\Psi(f_h)$.
We prove that $(F(h)-F(-h))/(2h)$ tends to zero along a sequence $h\downarrow0$.
The derivative exists by the two-point bound.
Its vanishing gives
\begin{align}
  \mathbb E_P[\sin\Psi(f)\,\Psi(L_e f)]&=0,\label{eq:ward}\\
  L_e f&=(|x|^2e-2(e\cdot x)x)\cdot\nabla f
                +2(\Delta-3)(e\cdot x)f .\notag
\end{align}
The \href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/7d14b66c2bc91ebcd5ba5d7d6dc376e5452d0fc2/UniqueCFT/Conformal/ObservationBoundPath.lean}{lattice estimate} bounds the sum of errors made by replacing a special conformal map by a different similarity in each small box.

\paragraph{Local observations and reflection.}
We describe the estimate behind \eqref{eq:ward}.
Write $q=2\Delta$ and $\eta=\min(q-1,1-\Delta)>0$.
First take $f$ supported in a small ball.
Use cells of width $1/N$ in the central region and of width $r=d/N$ in successive dyadic shells of radius $d$ out to distance $L$.
Keep the observation parameters fixed while taking the microscopic lattice limit.
One may align the mesh for the reflection planes by a relative change tending to zero, by \eqref{eq:transport}.

Use finitely many projections of the cell signal, with independent standard Gaussian noise added to the readings.
For a signal vector $S$ the density relative to the noise law at $y$ is
\begin{equation}\label{eq:signal}
       \mathbb E\exp\!\left(\langle y,S\rangle-\tfrac12|S|^2\right).
\end{equation}
Averaging the cosine over the added noise gives the same positive Gaussian factor for both signs of $h$.
This factor tends to one with the refinement.
The Hermite expansion of \eqref{eq:signal} turns the squared distance between two densities into a sum of squared differences of moment tensors divided by factorials.
On a small cell the pair bound controls the series.
In particular the squared two-point singularity is locally integrable because $2q<3$.
For a simultaneous displacement of two nearby arguments, the difference of their velocities is of the order of their distance.
This compensates the extra inverse distance in a first difference of the kernel.
The estimate therefore survives removal of the collision cutoff.

Reveal the cells in random order, telescoping the logarithm of the density as pure noise is replaced by observations.
For the term at a cell centered at $z$, restrict the other observations to a box of radius $Mr$.
The error from the omitted observations is controlled by screening through successive intervening layers.
The covariance comparison for Ising spins in a real external field \cite{Ding2023} is used here because conditioning on Gaussian readings produces such fields.
The estimate can be iterated to any fixed order $j$.
The order is chosen before passage to the microscopic limit.

After translation, rotation and dilation at $z$, the exact composition formula for \eqref{eq:special} leaves a special conformal parameter
\begin{equation}\label{eq:localparameter}
       b_z=r\,\frac{b-|b|^2 z}{D_b(z)},\qquad b=\pm he .
\end{equation}
The similarity has the correct law by fixedness.
The two leading residual parameters are $\pm rh e$.
Reflection in the coordinate plane through the cell exchanges these two signs.
After averaging the order of revelation, the local difference is even under spin reversal and odd under this spatial reflection, except for cells near layer boundaries.
The even part gains a factor of order $(r/d)^q$ across a gap of size $d$ at fixed macroscopic geometry.
The mirror difference gains a further power of $r/d$.
For boundary cells this last power is replaced by counting a layer of order $MN^2$ cells instead of $N^3$.

\paragraph{Summing the cells.}
The resulting bound on the absolute centered difference quotient, up to a constant depending on $f$, the small loss $\delta>0$ and $j$, is
\begin{align}
   &(N^8L^2+M^5N^2L^2)N^\delta h^{1-2\delta}
        +N^4 L^{1-q}h^{-\delta} \notag\\
   &\qquad +N^3(1+\log L)M^{-j}/h
        +(1+\log N)M^9 N^{-\eta+\delta}h^{-\delta}.
        \label{eq:fourerrors}
\end{align}
The four terms come from the finite difference, the outside layer, screening, and the sum of the local terms.
For the last term, the ordinary cell has the smaller of the reflection exponent $q+1$ and the local fluctuation exponent $3-\Delta$.
After paying for the number of cells and using the factor $r$ in \eqref{eq:localparameter}, the remaining power is $\min(q+1,3-\Delta)-2=\eta$.

Choose $0<\lambda<\eta/9$, $M=\lceil N^\lambda\rceil$, $L=N^A$ and $h=N^{-B}$.
Take $A>4/(q-1)$ and $B>2A+\max(8,2+5\lambda)$, then $j>(3+B)/\lambda$ and finally $\delta$ sufficiently small.
All four terms tend to zero.
This order of limits permits the observation grid to be fixed each time the microscopic estimates are applied.

Taking $f=\sum_i t_i f_i$ in \eqref{eq:ward} and differentiating in the $t_i$ gives the Ward equations for all even moments.
Odd moments vanish by spin reversal.
Translation and dilation remove the restriction on the support, and orthogonal invariance supplies every direction.
Localizing the tests at distinct points gives the equations for the smooth kernels.
Integration along the special conformal transformations, followed by composition with similarities, gives \eqref{eq:inversion} away from its pole.
This proves conformal covariance on the original fixed tangent.

\subsection{An entropy estimate on the lattice plane}\label{sec:entropy}

We turn to the source of fixed laws.
Take the joint law of the spins in the plane $x_0=0$.
For disjoint finite sets $D,E$ in the plane let $p_{D,E}(u,v)$ be the joint probability of the two spin patterns.
Form the matrix
\begin{equation}\label{eq:reduced}
    \rho_{D,E}(u,u')=\sum_v\sqrt{p_{D,E}(u,v)p_{D,E}(u',v)} .
\end{equation}
It is the reduced density matrix of the vector of square roots of the probabilities.
Refining the exterior pattern decreases each entry by Cauchy--Schwarz.
The limit $\rho_D$ as $E$ exhausts the exterior is positive semidefinite of trace one, is consistent under partial trace, and has the original spin law on its diagonal.

Define $S(D)=-\operatorname{Tr}\rho_D\log\rho_D$.
The off-diagonal entries in \eqref{eq:reduced} enter this entropy.
For three disjoint sets write $AB=A\cup B$ and use strong subadditivity \cite{LiebRuskai1973} in the form
\begin{equation}\label{eq:cmi}
     I(A:C\mid B)=S(AB)+S(BC)-S(B)-S(ABC)\geq0 .
\end{equation}
Average over the placement of the lattice by a translation in a fundamental cell and a planar rotation.
For a disk of radius $R$ swept a distance $u$ along a straight line, let $S_R(u)$ be the resulting average entropy of the union.
Applying \eqref{eq:cmi} to the two extensions of the initial disk gives
\begin{equation}\label{eq:tube}
 S_R(u)+S_R(v)-S_R(0)-S_R(u+v)\geq0,\qquad u,v\geq0 .
\end{equation}
The same comparison with an intervening segment gives decreasing increments.
Thus $S_R$ is concave and its asymptotic slope is the entropy per unit length $s(2R)$ of a strip of width $2R$.
Define
\begin{equation}\label{eq:excess}
 E_R(u)=S_R(u)-S_R(0)-u\,s(2R),\quad
 c_R=E_R'(0+),\quad i(w)=s_\infty-s(w),\quad s_\infty=\sup_{w>0}s(w).
\end{equation}
The function $E_R$ measures the excess over the asymptotic linear growth.
In particular $0\le E_R(u)\le u c_R$.

\paragraph{Two ways to vary a disk.}
The first derivative of the entropy of a growing disk and the first derivative of its straight sweep can be computed by adding one site at a time.
The increment at a boundary site is its conditional entropy in the region already exposed.
Averaging the translation turns the sum of increments into a boundary integral.
The normal velocity of the growing disk is one.
For a one-sided sweep it is the positive part of the cosine of the normal angle.
After rotation averaging the ratio of these two integrals is $\pi$.
The finite-site entropy bound controls the variation, and approximation at a boundary point gives the same mean increment in both integrals.
Consequently the perimeter-subtracted disk entropy satisfies
\begin{equation}\label{eq:disk}
   D(R)=S_R(0)-\pi R s_\infty,\qquad
   D'(R)=\pi\{c_R-i(2R)\}.
\end{equation}
The two terms on the right measure quite different distances.
The first is evaluated at zero extension, while the second measures the interaction of two parallel boundaries separated by the diameter.

We need an estimate that passes to a limit of magnetic fields.
At fixed $v>0$ one can test the excess by the secant $E_R(vR)/v$.
If $b(u)=E_R(u)$ and $u_j=2^{-j}u$, then
\begin{equation}\label{eq:dyadiccontact}
    b'(0+)-\frac{b(u)}u
       =\sum_{j\geq1}\frac{2b(u_j)-b(2u_j)}{2u_j}.
\end{equation}
Each numerator is precisely the averaged conditional information in \eqref{eq:tube} with equal arms.
The identity follows by telescoping the successive slopes.
It explains why control of finite extensions is useful, and why simply interchanging a continuum limit with the derivative at zero would discard information.

\paragraph{A family of smoothed potentials.}
We give the formula used to compare the two terms of \eqref{eq:disk}.
Use two radii $R,S$ and round the two sides of an opening of angle $\theta$ by circular arcs of these radii.
Write $J(R,S,\theta)$ for the horizontal entropy force obtained from the two sides.
It is the integral, with respect to height along the left side, of the change in the conditional entropy of an added site when the right side is included.
Submodularity fixes its sign.
Computing the change of the same region from the right gives the reversed formula with the radii exchanged.
This balance permits one to compare two openings by moving one side at a time.
The combination used in the proof is
\begin{equation}\label{eq:loop}
    U(R,S,\theta)
      =\tfrac12\{D(R)+D(S)\}+\pi(R+S)J(R,S,\theta).
\end{equation}
We use two independent log-radius offsets $\xi,\zeta$ uniform on a fixed bounded interval containing $[0,\log 3]$ in its interior.
Let $\rho$ be a probability density on $(0,1)$ proportional to $u^{p_0-1}$ times a cutoff, with $p_0>0$ small.
For $\theta_k=\theta_0 e^{-vk}$, $v>0$, and $k_\alpha(s)=(\alpha/2)e^{-\alpha|s|}$, put
\begin{equation}\label{eq:potential}
 \mathcal M_k(t)=
  \int_{\mathbb R} k_\alpha(s-t)
   \int_0^1 \rho(u)\,
    \mathbb E_{\xi,\zeta} U(e^{s+\xi},e^{s+\zeta},u\theta_k)
     \,du\,ds .
\end{equation}
All the entropies here are measured on the original lattice.
The two offsets let us use an averaged estimate for a pair of radii without restricting it to the diagonal $R=S$.

We record the three conclusions of the
\href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/7d14b66c2bc91ebcd5ba5d7d6dc376e5452d0fc2/UniqueCFT/Model/AngularEndpoint.lean}{plane comparison}.
They refer to the same family \eqref{eq:potential}.
\begin{enumerate}
\item For each sufficiently large $k$ there is a threshold $T_k$ beyond which
\begin{equation}\label{eq:slow-loss}
       \mathcal M'_k(t)\geq-e_k,\qquad
       e_k\geq0,\qquad (k+2)e_k\longrightarrow0 .
\end{equation}
For each such $k$ the values $\mathcal M_k(n)$ are bounded above along an unbounded sequence of integers.
The bound may depend on $k$.
\item Let $\mathcal E$ consist of the laws $P$ attained as
\begin{equation}\label{eq:equality}
  Y_{t_j}\longrightarrow P,\qquad
  \mathcal M'_{k_j}(t_j)\longrightarrow0,\qquad
  k_j,t_j\longrightarrow\infty,\quad t_j\ge T_{k_j}.
\end{equation}
Every member of $\mathcal E$ is fixed under \eqref{eq:transport}.
\item Write $L_k=k+2$.
Call a sequence as in \eqref{eq:equality} quiet if $t_j\geq T_{k_j}+2L_{k_j}$ and
\[
   \sup_{|s|\le L_{k_j}}
   |\mathcal M_{k_j}(t_j+s)-\mathcal M_{k_j}(t_j)|\longrightarrow0 .
\]
If $t_j$ and $u_j$ are quiet for the same increasing indices $k_j$ and both fields tend to the same law, then
\begin{equation}\label{eq:equal-value}
       \mathcal M_{k_j}(t_j)-\mathcal M_{k_j}(u_j)\longrightarrow0 .
\end{equation}
\end{enumerate}
The first assertion already implies that $\mathcal E$ is nonempty.
For each $k$ we can find arbitrarily late times with derivative at most $1/k$, since a larger derivative on a whole tail contradicts the upper bound along a sequence.
Use \eqref{eq:slow-loss} and compactness.
A diagonal choice in \eqref{eq:equality} also shows that $\mathcal E$ is closed.

\subsection{Equality in the plane comparison}\label{sec:equality}

We explain the main estimates leading to these three conclusions.

\paragraph{From finite extensions to a slope bound.}
Subdivide a rounded boundary into arcs.
At each join, compare the cost of a separate advance on each side with the cost of advancing their union.
The difference is a conditional information of the form \eqref{eq:cmi}.
When these differences are summed, the interior boundary terms cancel in pairs.
The exposed ends must be retained.
The horizontal force term in \eqref{eq:loop} accounts for the first variation at these ends.
One first keeps a polygon fixed in this calculation, then controls the loss in replacing its sides by the circular boundary.
The estimate is applied to secants of fixed positive length, as in \eqref{eq:dyadiccontact}.
This makes it possible to pass the entropy inequalities to observations in separated regions.

The radius average and the convolution in \eqref{eq:potential} put the strip and disk terms on the same scale.
The cost of decreasing the opening is controlled by the sum of the two one-sided changes, using the balance of the two force integrals.
With $p_0$ and then the speed $v$ chosen small, the nonnegative information terms absorb this cost up to a geometric error in $k$.
One obtains the lower slope bound for fixed $k$ and also a lower bound along a step in which time advances by one and the opening decreases from $\theta_k$ to $\theta_{k+1}$.
Only the former is needed for \eqref{eq:slow-loss}.
The latter controls the comparison of different openings in \eqref{eq:equal-value}.
The upper bound along a sequence follows from the strip estimate and the disk bound after perimeter subtraction at a fixed opening.

\paragraph{Why equality fixes the field.}
Suppose \eqref{eq:equality} holds.
In the limit the disk variation has no room for a positive excess over the strip contribution.
One needs both directions of comparison here.
For the lower bound, retain two separated finite observations on opposite sides of a strip and repeat them along the strip.
Taking the length large gives the information per unit length from such tests.
For the other direction use \eqref{eq:dyadiccontact} on two finite extensions of a disk.
Refining their common cut leaves a sum of nonnegative losses.
The strip comparison gives the reverse bound on the limiting slope.
The positive averaging weights then force equality at almost every radius and make the terminal loss of each admissible refinement tend to zero.

The equality argument uses the vacuum of the reconstruction of this very tangent.
For a disk on the time-zero plane, compare the vacuum algebras of its causal diamond and of the two displaced cuts.
The loss bound just obtained controls the error in the corresponding modular evolutions on vacuum vectors.
One can subdivide the displacement, with the error estimated by Cauchy--Schwarz from the sum of the information losses.
At equality this identifies the action of the two diamond evolutions on the magnetic field in a thin time window.
In the limit of shrinking windows their difference gives the dilation generator associated to the future cone.
Its action $U(s)$ on time translations $V(t)$ satisfies
\begin{equation}\label{eq:cone}
       U(s)V(t)U(s)^{-1}=V(e^s t).
\end{equation}
On a magnetic insertion regularized by positive Euclidean time, \eqref{eq:cone} fixes the change in the regularization time.
The remaining scalar in the infinitesimal action is common to all positive regularization times.
Taking the window width to zero and testing the field fixes that scalar, hence the exponent in \eqref{eq:dilation}.
This gives fixedness of the law in the units of \eqref{eq:orbit}.
Section~\ref{sec:fixed} now supplies conformal covariance for each of these laws.

\paragraph{Why the value comparison uses two endpoints.}
Consider a quiet window.
The moving-opening estimate bounds the error in replacing a measurement at its small opening by one at an auxiliary fixed opening.
One sums the one-step bounds over successive openings.
The changes in the potential at the two times used by this sum are controlled by the oscillation on the window, and the remaining errors form a geometric tail.
At the fixed opening the two arcs can be tested by separated finite observations.
Cut the loop into overlapping pieces, use the two orientations of each cut, and add the resulting comparisons.
The contributions from the artificial cuts cancel.
The finite observations left on the two sides have the same limits whenever the magnetic laws agree.
The reverse comparison uses the complementary pieces of the same loop.
One takes the lattice limit at fixed auxiliary opening before sending that opening to zero.
This gives \eqref{eq:equal-value}.
In particular no absolute entropy of a continuum disk has to be assigned a value.

\subsection{Local control near a fixed law}\label{sec:chart}

The equality argument identifies the symmetries of each member of $\mathcal E$.
It does not compare different members.
In fact a curve can have vanishing speed on every bounded time interval and still visit two disjoint neighborhoods infinitely often.
We need an estimate uniform in the duration of a visit.

Here is the precise conclusion we use.
For every nonempty subset $\mathcal A\subseteq\mathcal E$ there are $P\in\mathcal A$ and a neighborhood $V$ of $P$ with the following property.
Suppose $a_j\le b_j$, $a_j\to\infty$ and
\begin{equation}\label{eq:visit}
   Y_t\in V\quad(a_j\le t\le b_j),\qquad
   Y_{a_j}\longrightarrow P_-,\qquad Y_{b_j}\longrightarrow P_+,
   \qquad P_\pm\in\mathcal A .
\end{equation}
Then $P_-=P_+$.
Only the endpoint laws belong to $\mathcal A$ by hypothesis.
The intermediate laws need only stay in $V$.
The freedom to choose $\mathcal A$ will allow us to apply this assertion twice.

\paragraph{Coordinates for a change of scale.}
If $\mathcal A$ has an isolated point, take a neighborhood whose closure meets $\mathcal A$ only there.
Otherwise work near an accumulation point of $\mathcal A$.
Use a finite alphabet of local observations of the spins, with strictly positive conditional probabilities.
On a grid of blocks, one coordinate is the change in the logarithm of a cylinder probability when the central letter $a_0$ is replaced by $a$ while the surrounding letters $u$ are held fixed,
\begin{equation}\label{eq:ratio-coordinate}
    \log\frac{\mathbb P(\sigma^{\rm obs}_0=a,\ \sigma^{\rm obs}_{\rm ext}=u)}
                   {\mathbb P(\sigma^{\rm obs}_0=a_0,\ \sigma^{\rm obs}_{\rm ext}=u)} .
\end{equation}
One records how these conditional ratios change as the surrounding box increases.
An exponential weight on the increments gives a Banach space of coordinates.
The observation rule includes a calibration of the magnetic scale.
The same calibration applies to all steps of a visit to a sufficiently small neighborhood.

There are two distinct issues in passing from observations to a dynamical system.
First, the conditional law of fine observations given coarse observations must be insensitive to boundary data far away.
The proof bounds the effect of changing that data by exposing successive annuli.
Iterating the contraction on local functions modulo constants makes the dependence on a distant initialization tend to zero.
Thus on approaches to a fixed law the admissible coordinates have a single limit.
Conversely the magnetic law is recovered by testing the calibrated observations on progressively larger blocks.
This separates distinct physical endpoint laws.

Second, one needs estimates for nearby conditional probabilities, including those that do not come from a second physical lattice model.
For a sufficiently large odd blocking factor the sums over fine letters admit an expansion by connected sets of blocks.
Taking logarithms of ratios cancels components disjoint from the changed letter.
The expansion converges with room in the weight controlling the radius, also for small complex variations of the input.
The loss of the tail under projection onto finitely many radii yields a compact derivative in a stronger norm.
These estimates give a real analytic map $T$ near the limiting coordinates $q$.
On the relevant compact set it implements the actual one-step update of the conditional probabilities.
It is enough to have this agreement along visits to the neighborhood.

\paragraph{The finite-dimensional part.}
Restrict to the sector invariant under cubic symmetries.
The linearized map at $q$ splits into contracting, expanding and neutral subspaces.
Compactness gives finite multiplicity away from zero.
The physical input to the spectral analysis is the conformal covariance proved in Section~\ref{sec:fixed}.
A variation of a conditional ratio marks a block.
After transfer through an annulus its visible part is represented by an insertion in radial quantization.
A scalar insertion of dimension $d$ rescales by the volume factor times the field factor, hence by $b^{3-d}$ for block factor $b$.
The proof also controls variations invisible at a distance, using the decay of their exterior conditional expectations.
In the sector in question the neutral action is the identity and the neutral space injects into the symmetric level of dimension three.
Here dimension three refers to the dilation eigenvalue.
It gives no count of the neutral directions.

Let $\Pi$ denote the neutral projection.
The analytic change of variables
\begin{equation}\label{eq:coordinate}
       y\longmapsto\Pi(y-q)-(1-\Pi)(Ty-y)
\end{equation}
has invertible derivative at $q$.
Setting the complementary coordinate equal to zero determines a point $y(x)$ for small $x\in\operatorname{ran}\Pi$.
The remaining fixed point equation is
\begin{equation}\label{eq:drift}
        f(x)=\Pi(Ty(x)-y(x))=0,\qquad f(0)=0,\quad Df(0)=0 .
\end{equation}
This construction solves the complementary \emph{fixed point equation}.
An actual orbit can leave the graph $y(x)$, so we keep track of the complementary displacement as well.

\paragraph{The pairing from magnetic correlations.}
The image of the neutral space carries the positive inner product obtained by reflection in a sphere.
Injectivity makes the pullback positive definite.
The quantitative statement needed away from the base point is the following estimate on a $C^1$ family of bilinear forms $G_x$,
\begin{align}
 G_0(u,u)&\geq c\|u\|^2,\label{eq:positive}\\
 |G_x(Df(x)u,v)-G_x(Df(x)v,u)|
   &\leq C\|f(x)\|\,\|u\|\,\|v\| .\label{eq:skew}
\end{align}
The factor $\|f(x)\|$ is essential where the drift is much smaller than the distance to the base point.

The \href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/7d14b66c2bc91ebcd5ba5d7d6dc376e5452d0fc2/UniqueCFT/Model/Report/Spatial/ActualRelative.lean}{pairing argument} compares two orders of insertion.
Work along a parameter arc, keeping coefficients up to a finite order at which the fixed point equation still holds.
At each such order, differentiation of a normalized expectation inserts a centered variation of the conditional law.
The Ward identities move the enclosing sphere past the other insertion.
The two ways of evaluating the same variation give the symmetry of the linearized action against the two-point pairing to that order.
The calculation uses annuli with separated supports, so that the lower-order insertions appearing in the two computations can be identified before taking any short-distance limit.
Induction in the order of the arc gives the identities up to the order of vanishing of the residual.
Analytic approximation and a finite-dimensional order comparison turn these identities into \eqref{eq:skew}.
The use of finite jets is useful here because the zero set of \eqref{eq:drift} need not have been shown to be a manifold.

\subsection{An estimate independent of the length of a visit}\label{sec:length}

Put $v(x)=\|f(x)\|$ and $\omega_x=G_x(f(x),\cdot)$.
By \eqref{eq:positive}, $\omega_x(f(x))\gtrsim v(x)^2$ on a small ball.
Differentiating $\omega$ and using \eqref{eq:skew} bounds its exterior derivative by $C v(x)$.
For comparison, integrating a bound of order $\|x\|$ would lose control of paths that stay very close to the zero set of $f$.

\paragraph{An approximate primitive.}
On an edge from $x$ to $y$ write
\[
     A(x,y)=\tfrac12(\omega_x+\omega_y)(y-x),
     \qquad s=v(x)+v(y),\qquad d=\|y-x\| .
\]
The estimate at the heart of the finite-dimensional argument is uniform over all finite polygonal chains in a sufficiently small closed ball.
There is a $\beta\in(0,1)$ such that for every $\epsilon>0$ the ball can be chosen so that
\begin{align}
  \left|\sum_{i=0}^{m-1} A(x_i,x_{i+1})\right|
  &\leq v(x_0)^{1+\beta}+v(x_m)^{1+\beta}\notag\\
  &\quad+\epsilon\sum_{i=0}^{m-1}
           \bigl[s_i+(s_i d_i)^{\beta/4}\bigr]d_i ,
  \label{eq:chain}
\end{align}
where $s_i,d_i$ are the two quantities for the $i$th edge.
In particular the radius is chosen before $m$.

Here are the main steps of the
\href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/7d14b66c2bc91ebcd5ba5d7d6dc376e5452d0fc2/UniqueCFT/Analysis/Rigidity/Chain/TariffLocal.lean}{chain estimate}.
Work in Euclidean coordinates on the neutral space.
At points of positive residual put $\ell(x)=-\log v(x)^2$.
One constructs simultaneous directions $U(x)$ of norm at most one satisfying
\begin{align}
  D(v^2)_x U(x)&\geq\tfrac12\ell(x)v(x)^2,\qquad
  |\omega_x(U(x))|\leq v(x)^{1+\beta},\label{eq:velocity}\\
  \langle y-x,U(y)-U(x)\rangle
    &\geq-\tfrac{\beta}{100}\min(\ell(x),\ell(y))\,d^2 .
     \label{eq:twospeeds}
\end{align}
The negative directions point into the ball at its boundary.
Under motion in the negative directions, the first estimate gives a decrease in the residual, while the second line limits the possible increase in an edge length.

One starts with finitely many points.
Apply the analytic estimates to their residuals and to pairwise differences, allowing coincident points.
The radius obtained in this way can depend on the size of the sample.
To obtain a common radius, one uses positive linear dependence of the constraints on velocities to reduce a failed selection to sparse constraints.
Their successive reductions form a tree.
Order its leaves by a depth-first traversal and subtract the affine increments from the root to each leaf.
This reduces the choices at different depths to simultaneous inequalities on a line.
The bounds so obtained are uniform in the depth.
An interpolation on neighborhoods whose sizes are controlled by the residual then gives the directions for all points of positive residual.
For the second bound in \eqref{eq:velocity} one applies a gradient estimate to the analytic scalar function $(x,\lambda)\mapsto\lambda(f(x))$ on the product with the dual space, and uses \eqref{eq:skew}.

If \eqref{eq:chain} fails, choose the least possible number of edges and, for that number, maximize the excess of the left side over the right side.
Cutting at a vertex of zero residual would split the chain without any new endpoint cost.
The analogous comparison at an edge whose length is large compared with the smaller endpoint residual reduces the number of edges.
The remaining edges are short relative to both residuals.
Move each vertex a small distance in its negative direction from \eqref{eq:velocity}.
In the first variation of the sum of the $A$'s, the contributions of $\omega$ evaluated on the motion of an interior vertex cancel between neighboring edges.
The antisymmetric error is controlled by \eqref{eq:skew}.
The two free endpoint terms are bounded by \eqref{eq:velocity}.
By \eqref{eq:twospeeds} the decrease of the residual terms dominates the possible increase from stretching the edges.
Since the minimum of $\ell$ on the positive-residual part of a small ball can be made arbitrarily large, this gives a strict improvement of the maximum, a contradiction.

To see how \eqref{eq:chain} supplies a potential, take the supremum over all paths ending at $x$ of the signed sum of $A$ minus the edge costs and the initial cost $v(x_0)^{1+\beta}$.
The path with no edges and \eqref{eq:chain} give the lower and upper bounds $-v(x)^{1+\beta}\leq H(x)\leq v(x)^{1+\beta}$.
In particular $H$ vanishes on the zero set.
Appending an edge in either direction gives
\begin{equation}\label{eq:weak}
  |H(y)-H(x)-A(x,y)|
     \leq\epsilon\bigl[s+(sd)^{\beta/4}\bigr]d .
\end{equation}
For increments of size comparable to $v(x)$ it is the infinitesimal form of this bound that is useful.
Subdivide the increment into arbitrarily short edges.
The terms with the extra power of the edge length disappear in the sum.
For the step from $x$ to $x+f(x)$ the residual stays comparable to $v(x)$ since $Df(0)=0$.
Choosing $\epsilon$ small gives a positive gain of order $v(x)^2$ in $H$.

\paragraph{Putting the other directions back.}
The same subdivision with a perturbed endpoint gives, locally,
\begin{equation}\label{eq:perturb}
 H(x')-H(x)\ \geq\ c\|f(x)\|^2-C\|x'-x-f(x)\|^2 .
\end{equation}
Indeed the principal term is $G_x(f(x),f(x))$.
The additional term is bounded by a constant times $\|f(x)\|\|x'-x-f(x)\|$ plus a quadratic error, and can be absorbed using \eqref{eq:positive}.
For the actual change of coordinates, the last square in \eqref{eq:perturb} is controlled by the complementary displacement with an arbitrarily small coefficient after shrinking the neighborhood.

Use adapted norms on the contracting and expanding subspaces.
Add the squared size of the expanding displacement to the center potential and subtract the squared size of the contracting displacement.
Both contributions increase under the linearized update.
The spectral gaps absorb the perturbation in \eqref{eq:perturb} and the nonlinear errors in the two complementary components.
Writing $E_i$ for the resulting energy along a confined block orbit $y_i$, one obtains numbers $v_i\geq0$ and constants $c,C>0$, $1/2\leq\theta<1$, such that
\begin{align}
 E_{i+1}-E_i&\geq c v_i^2,&
 \|y_{i+1}-y_i\|&\leq C v_i,\label{eq:step}\\
 |E_i|^\theta+|E_{i+1}|^\theta&\leq C v_i .&&\label{eq:slope}
\end{align}
The quantity $v_i$ includes the sizes of both complementary displacements.
The exponent below one in \eqref{eq:slope} comes from a power greater than one in the bound on the center potential.
The signed function $J(t)=\operatorname{sgn}(t)|t|^{1-\theta}$ has derivative $(1-\theta)|t|^{-\theta}$ off zero.
Integrating on the interval $[E_i,E_{i+1}]$, splitting at zero if necessary, gives
\begin{equation}\label{eq:length}
   \sum_{i=m}^{n-1}\|y_{i+1}-y_i\|
     \leq C'\bigl(J(E_n)-J(E_m)\bigr).
\end{equation}
Indeed, for $v_i>0$ the derivative on that interval is bounded below by a positive constant times $1/v_i$.
This is the step that turns a bound on squared displacements into a bound on total length.

We apply \eqref{eq:length} to \eqref{eq:visit}.
For a bounded duration the assertion follows immediately from \eqref{eq:transport}.
Otherwise pass to intervals of diverging duration and sample them on the logarithmic grid of the block transformation.
Rounding the endpoints changes their times by a bounded amount.
For any fixed number of steps, samples inward from an endpoint still have the same limiting magnetic law as that endpoint.
One can therefore trim a number of steps tending to infinity sufficiently slowly at the two ends.
Bounded energy and \eqref{eq:step} give steps of vanishing size in these trimmed regions, and \eqref{eq:slope} makes the energy there tend to zero.
The conditional coordinates at the selected steps converge to the coordinates of $P_-$ and $P_+$, respectively.
By \eqref{eq:length} their distance tends to zero.
Recovery of the magnetic law gives $P_-=P_+$.
This proves the
\href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/7d14b66c2bc91ebcd5ba5d7d6dc376e5452d0fc2/UniqueCFT/Model/Report/Spatial/Hereditary.lean}{endpoint assertion} for each nonempty subfamily.

\subsection{Convergence through all scales}\label{sec:convergence}

The \href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/7d14b66c2bc91ebcd5ba5d7d6dc376e5452d0fc2/UniqueCFT/Selection/HereditaryLimit.lean}{selection argument} combines \eqref{eq:slow-loss}, \eqref{eq:equal-value} and \eqref{eq:visit}.
The distinction between a bound on a derivative and a bound on its integral is important.
The error $e_k$ in \eqref{eq:slow-loss} can accumulate over an arbitrarily long interval, so monotonicity of a limiting function cannot simply be assumed.

\paragraph{A change of law forces a gain.}
For every $\epsilon>0$ there is $\delta>0$ such that, for all sufficiently large $k$, if integers $a<b$ are sufficiently late and $d(Y_a,Y_b)\geq\epsilon$, then
\begin{equation}\label{eq:passage}
       \mathcal M_k(n+1)-\mathcal M_k(n)\geq\delta
             \quad\text{for some }a\leq n<b .
\end{equation}
The threshold may be increased so that $T_k\to\infty$.

First, such a passage must leave a fixed neighborhood of $\mathcal E$.
Otherwise take late passages of diameter bounded below whose integer samples approach $\mathcal E$ uniformly.
Let $\mathcal A$ consist of all limits of samples on those passages.
It is a nonempty subset of $\mathcal E$.
Choose $P,V$ by \eqref{eq:visit} and a sample approaching $P$.
At least one endpoint of the passage stays away from $P$.
Going towards that endpoint, stop at the first exit from a smaller ball about $P$ with closure in $V$.
Bounded time shifts leave limits in $\mathcal E$ unchanged, so the sample just inside the ball and the first sample outside have the same limiting law.
That law is in $\mathcal A$ and differs from $P$.
The intervening unit intervals stay in $V$ by the same bounded-shift argument.
This contradicts \eqref{eq:visit}.

Second, at a sample a fixed distance from $\mathcal E$ the derivative must be bounded below by a positive constant throughout the following unit step.
Indeed, if a sequence of derivatives on these steps tended to zero, compactness and \eqref{eq:equality} would give a limit in $\mathcal E$.
Shifting back by at most one unit would put the original limiting law there too.
The lower bound \eqref{eq:slow-loss} excludes a negative limiting derivative.
This proves \eqref{eq:passage}, with the same argument allowing the last endpoint of the passage to be omitted.

\paragraph{A gain would force a drop.}
Suppose the integer orbit is not Cauchy.
For some fixed $\epsilon$ there are arbitrarily late passages with endpoint distance at least $\epsilon$.
For each large $k$ mark all steps satisfying \eqref{eq:passage}.
There are infinitely many.
For a fixed $k$, immediately after arbitrarily late marked steps the potential must fall by at least $\delta/2$ before or at the next marked time.
Indeed, suppose that from some mark onwards this never happens.
Then the value just before each mark is at least $\delta/2$ larger than the value just before the preceding one.
Moreover, \emph{every} integer sample between the two marks exceeds the earlier starting value by at least $\delta/2$.
This contradicts the upper bound on an unbounded sequence of integers, even if that sequence avoids all marks.

\paragraph{Localizing a drop.}
We give the last argument in more detail because it removes any need for isolation of the fixed laws.
Say that an open region $U$ admits repeated drops if, for arbitrarily large $k$, there is an integer interval $[a,b]$ beyond $T_k$ with
\begin{equation}\label{eq:drop}
    Y_n\in U\quad(a\leq n\leq b),\qquad
    \mathcal M_k(a)-\mathcal M_k(b)\geq d_0
\end{equation}
for a fixed $d_0>0$.
The preceding gain argument gives this property for the whole space.
On each interval take a maximum, then a minimum on the interval from that maximum to the right endpoint.
The loss bound implies that the two times are separated by at least $d_0/e_k$ when $e_k>0$.
Move both ends inwards by $3L_k$.
The potential changes by at most $3L_ke_k$ at each end and its oscillation in the adjacent windows is $O(L_ke_k)$.
A mean value argument gives quiet times within one unit of the new endpoints.
The resulting interval $[p,q]$ still has a drop bounded below, and throughout it the potential lies between its endpoint values up to $O(L_ke_k)$.

By compactness and stability under bounded time shifts, its endpoint laws converge along a subsequence to $P_-,P_+\in\mathcal E$.
They must be different by \eqref{eq:equal-value}.
In fact arbitrarily small balls about \emph{each} of these two laws admit repeated drops.
For the left endpoint, follow the interval to the first exit from a small ball about $P_-$.
By \eqref{eq:passage} some step before this exit has a gain bounded below.
Since the potential cannot exceed the left endpoint value by more than $O(L_ke_k)$, an earlier drop of comparable size must already have occurred inside the ball.
At the right endpoint use the last entrance into the ball and the lower bound by the right endpoint value.
The drop size may depend on the ball.

Let $\mathcal A$ now be the set of laws in $\mathcal E$ all of whose neighborhoods admit repeated drops.
It is nonempty by the preceding argument.
Choose $P,V$ for this particular $\mathcal A$ by \eqref{eq:visit}.
Take repeated drops in a small ball about $P$ such that each intervening unit interval stays in $V$.
This is possible by bounded-shift stability at $P$.
Localization gives two distinct endpoint limits, both in $\mathcal A$.
Equation~\eqref{eq:visit} forces them to coincide.
The contradiction proves that the integer orbit is Cauchy.
A member of the nonempty set $\mathcal E$ is an integer-time limit by rounding its realizing times.
It is therefore the unique integer-time limit.
A last application of \eqref{eq:transport} fills the gaps between consecutive integers.

\subsection{Return to the continuum field units}\label{sec:units}

Denote the full limit in the units of \eqref{eq:orbit} by $P$.
Fixedness gives a unique exponent $\Delta$.
The exact mesh identity and moment convergence yield
\begin{equation}\label{eq:regular-variation}
   \frac{s_{ra}(p)}{s_a(p)}
      \longrightarrow r^3\|\Psi(p_r)\|_2=r^\Delta
      \qquad(r>0,\ \Psi\sim P).
\end{equation}
Section~\ref{sec:fixed} applies to $P$.
If its two-point coefficient is $A>0$, put $\Phi=A^{-1/2}\Psi$ and take
$z(a)=A^{-1/2}/s_a(p)$ for sufficiently small $a$, extending it by positive values elsewhere.
The field has the normalization \eqref{eq:unit}.
Convergence of every mixed moment follows by applying the moment result of Part~I along every sequence tending to zero.

For the \href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/7d14b66c2bc91ebcd5ba5d7d6dc376e5452d0fc2/UniqueCFT/Limit/Classification.lean}{classification}, suppose $w(a_j)M_{a_j}\Rightarrow\eta\ne\delta_0$.
Use the probe $p$ fixed in Section~\ref{sec:orbit}.
Theorem~2.9 of \cite{PartI} gives convergence of moments on this very sequence, and the limiting second moment at $p$ is positive.
Taking the ratio of the two standard deviations shows that
\[
   \frac{w(a_j)}{z(a_j)}
   \ \longrightarrow\
    \left(\frac{\int\omega(p)^2\,d\eta(\omega)}
                    {\int\omega(p)^2\,d\mu(\omega)}\right)^{1/2}=c>0 .
\]
Continuity of scalar multiplication gives $\eta=D_c\mu$.
The same second moment fixes $c$ uniquely, and comparison of \eqref{eq:dilation} at a single $r\ne1$ fixes the exponent.
Multiplication of the Schwinger distributions of degree $n$ by $c^n$ is compatible with Wick rotation.
Uniqueness of the continuation gives \eqref{eq:w-rescale} for every reconstruction.
This completes the sketch of Theorem~\ref{thm:unique}.

\section{Comparison with Huang's construction}\label{sec:comparison}

Both constructions give convergence of the critical spin field through all scales and conformal covariance of the limit.
Huang normalizes the spin field to have unit variance when smeared against a fixed Gaussian test function.
The same work gives a construction in finite cubes, convergent operator product expansions and a stress tensor~\cite[Theorem~1.1]{HuangCFT}.
In Theorem~\ref{thm:unique} we pass from variance units to the unit two-point coefficient \eqref{eq:unit} and classify every nonzero weak limit under an arbitrary positive deterministic normalization.
The moment convergence of Part~I gives the normalization ratio $c$ in \eqref{eq:ratio} along the original sequence.
The limiting law is $D_c\mu$, its scaling dimension is $\Delta$, and every Wightman reconstruction satisfies $\widetilde W_n=c^nW_n$ as in \eqref{eq:w-rescale}.

\paragraph{From dilations to special conformal transformations.}
Both proofs use conformal covariance before uniqueness is known, and both establish it for every subsequential law fixed under normalized dilations.
Huang proves that fixedness is equivalent to a modular identity on the light cone~\cite[Theorem~31.5]{HuangCFT}.
The dependence of the disk modular generator on the two tips of the causal diamond then determines the special conformal action on the spin~\cite[Theorems~23.1 and 23.7]{HuangCFT}.
In Section~\ref{sec:equality} we use the modular evolutions of causal diamonds to obtain dilations at equality in the entropy estimate.
The passage from dilations to \eqref{eq:ward} in Section~\ref{sec:fixed} is Euclidean.
We compare $\mathbb E_P\cos\Psi(f_h)$ and $\mathbb E_P\cos\Psi(f_{-h})$ using noisy observations in small cells.
After screening distant observations and removing a similarity in each cell, reflection exchanges the leading residual parameters $\pm rh e$ in \eqref{eq:localparameter}.
The resulting cancellation supplies the extra power needed to sum the local errors in \eqref{eq:fourerrors}.

\paragraph{Drift near a conformal law.}
Both arguments use a positive pairing on states of scaling dimension three to construct an approximate primitive.
Huang estimates the exterior derivative of a one-form at the moment coordinates visited on approach to a conformal law and constructs the primitive by a Lipschitz conic contraction~\cite[Theorem~42.10 and Lemma~43.1]{HuangCFT}.
We solve the complementary fixed point equation and obtain the drift $f$ of \eqref{eq:drift} on a whole neighborhood in the neutral space.
There \eqref{eq:skew} gives $\|d\omega_x\|\le C\|f(x)\|$ for $\omega_x=G_x(f(x),\cdot)$.
The radius in the polygonal estimate \eqref{eq:chain} is independent of the number of edges.
This uniformity gives the approximate primitive \eqref{eq:weak} and ultimately the length bound \eqref{eq:length} for arbitrarily long visits.

\paragraph{Selection of the limit.}
Huang maximizes a continuous functional on the compact space of subsequential laws.
The functional is monotone along normalized dilations.
If convergence to a maximizer $P$ failed, a subsequence of first exits from a neighborhood of $P$ would yield a law $Q\ne P$.
The length estimate for visits and the bound on the variation of spin ratios imply that the backward dilations of $Q$ converge to $P$~\cite[Theorems~34.1 and 43.2]{HuangCFT}.
Maximality and the equality case of monotonicity then force $Q=P$~\cite[Theorems~1.2 and 31.5]{HuangCFT}.

Our potentials $\mathcal M_k$ are measured on the original lattice, one for each angular scale $\theta_k$ in \eqref{eq:potential}.
The error in \eqref{eq:slow-loss} can accumulate over a long visit.
By comparing complementary cuts of a loop we show that two quiet sequences with the same indices $k_j$ and the same limiting law have vanishing potential difference \eqref{eq:equal-value}.
The entire selection argument is unchanged if we add an arbitrary constant $c_k$ to each $\mathcal M_k$, even when the $c_k$ are unbounded.

The key freedom in \eqref{eq:visit} is that we can choose \emph{any} nonempty subset $\mathcal A$ of the equality set $\mathcal E$.
For some $P\in\mathcal A$ there is a neighborhood $V$ of $P$ such that every sequence of late visits confined to $V$ with endpoint limits in $\mathcal A$ has equal endpoint limits.
The intervening laws need only stay in $V$.
If the integer orbit failed to be Cauchy, the gains in \eqref{eq:passage} and the upper bound along an unbounded sequence of integers would force repeated drops of the form \eqref{eq:drop}.
We can now take $\mathcal A$ to consist of the laws around which such drops recur in every neighborhood.
Localizing a drop in the neighborhood supplied by \eqref{eq:visit} gives two endpoint limits in $\mathcal A$.
The drop and \eqref{eq:equal-value} force them to be distinct, contradicting \eqref{eq:visit}.
Thus the argument proves convergence without selecting a candidate limit in advance.

\paperAcknowledgement

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\begingroup
\expandafter\def\csname @openbib@code\endcsname{\setlength{\parsep}{0pt}}

\endgroup

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%


\begin{thebibliography}{99}

\bibitem{Aizenman2015}
M. Aizenman, H. Duminil-Copin, and V. Sidoravicius. ``Random currents and continuity of {Ising} model's spontaneous magnetization''. In: \emph{Commun. Math. Phys.} 334 (2015), pp.~719--742. \textsc{doi}: \href{https://doi.org/10.1007/s00220-014-2093-y}{\nolinkurl{10.1007/s00220-014-2093-y}}.

\bibitem{PartI}
Chi-Ming Chang, Reiko Liu, Wen-Jie Ma, and Fengjun Xu. \emph{From the {3D} Lattice {Ising} Model to the {Ising CFT}. {I}. {A} Non-{Gaussian} Interacting Quantum Field Theory}. Hexagon 2612.02172v1. 2026. \textsc{url}: \url{https://hexagonmath.org/2612.02172v1}.

\bibitem{Osterwalder1973}
K. Osterwalder and R. Schrader. ``Axioms for {Euclidean} {Green's} functions''. In: \emph{Commun. Math. Phys.} 31 (1973), pp.~83--112. \textsc{doi}: \href{https://doi.org/10.1007/BF01645738}{\nolinkurl{10.1007/BF01645738}}.

\bibitem{Osterwalder1975}
K. Osterwalder and R. Schrader. ``Axioms for {Euclidean} {Green's} functions {II}''. In: \emph{Commun. Math. Phys.} 42 (1975), pp.~281--305. \textsc{doi}: \href{https://doi.org/10.1007/BF01608978}{\nolinkurl{10.1007/BF01608978}}.

\bibitem{Narwhal2026}
{Nihilist Narwhal}. \emph{Fourth cumulants at every scale in the critical three-dimensional {Ising} model}. Hexagon 2612.01832v1. 2026. \textsc{url}: \url{https://hexagonmath.org/2612.01832v1}.

\bibitem{Camia2015}
F. Camia, C. Garban, and C.~M. Newman. ``Planar {Ising} magnetization field {I}. {Uniqueness} of the critical scaling limit''. In: \emph{Ann. Probab.} 43 (2015), pp.~528--571. \textsc{doi}: \href{https://doi.org/10.1214/13-AOP881}{\nolinkurl{10.1214/13-AOP881}}.

\bibitem{Qiu2026}
Z. Qiu. \emph{Universal rotational invariance of two-point functions in cubic lattice models: {Ising}, {Potts} and $O(N)$}. 2026. arXiv: \href{https://arxiv.org/abs/2611.35889v1}{\nolinkurl{2611.35889v1}}. \textsc{url}: \url{https://arxiv.org/abs/2611.35889v1}.

\bibitem{Delamotte2016}
B. Delamotte, M. Tissier, and N. Wschebor. ``Scale invariance implies conformal invariance for the three-dimensional {Ising} model''. In: \emph{Phys. Rev. E} 93 (2016), p.~012144. \textsc{doi}: \href{https://doi.org/10.1103/PhysRevE.93.012144}{\nolinkurl{10.1103/PhysRevE.93.012144}}.

\bibitem{Meneses2019}
S. Meneses, J. Penedones, S. Rychkov, J.~M. Viana Parente Lopes, and P. Yvernay. ``A structural test for the conformal invariance of the critical {3d} {Ising} model''. In: \emph{J. High Energy Phys.} 04 (2019), p.~115. \textsc{doi}: \href{https://doi.org/10.1007/JHEP04(2019)115}{\nolinkurl{10.1007/JHEP04(2019)115}}.

\bibitem{Rychkov2017}
S. Rychkov, D. Simmons-Duffin, and B. Zan. ``Non-gaussianity of the critical {3d} {Ising} model''. In: \emph{SciPost Phys.} 2 (2017), p.~001. \textsc{doi}: \href{https://doi.org/10.21468/SciPostPhys.2.1.001}{\nolinkurl{10.21468/SciPostPhys.2.1.001}}.

\bibitem{HuangCFT}
T.~C. Huang. \emph{Construction of the three-dimensional {Ising} conformal field theory}. Hexagon 2612.02399v1. 2026. \textsc{url}: \url{https://hexagonmath.org/2612.02399v1}.

\bibitem{Shmalo2026}
Yitzchak Shmalo. \emph{Strict power decay of critical {Ising} correlations in three dimensions}. Zenodo. 2026. \textsc{doi}: \href{https://doi.org/10.5281/zenodo.25190341}{\nolinkurl{10.5281/zenodo.25190341}}.

\bibitem{Messager1977}
A. Messager and S. Miracle-Solé. ``Correlation functions and boundary conditions in the {Ising} ferromagnet''. In: \emph{J. Stat. Phys.} 17 (1977), pp.~245--262. \textsc{doi}: \href{https://doi.org/10.1007/BF01040105}{\nolinkurl{10.1007/BF01040105}}.

\bibitem{Lebowitz1974}
J.~L. Lebowitz. ``{GHS} and other inequalities''. In: \emph{Commun. Math. Phys.} 35 (1974), pp.~87--92. \textsc{doi}: \href{https://doi.org/10.1007/BF01646608}{\nolinkurl{10.1007/BF01646608}}.

\bibitem{Ding2023}
J. Ding, J. Song, and R. Sun. ``A new correlation inequality for {Ising} models with external fields''. In: \emph{Probab. Theory Related Fields} 186 (2023), pp.~477--492. \textsc{doi}: \href{https://doi.org/10.1007/s00440-022-01132-1}{\nolinkurl{10.1007/s00440-022-01132-1}}.

\bibitem{LiebRuskai1973}
Elliott H. Lieb and Mary Beth Ruskai. ``Proof of the Strong Subadditivity of Quantum-Mechanical Entropy''. In: \emph{J. Math. Phys.} 14 (1973), pp.~1938--1941. \textsc{doi}: \href{https://doi.org/10.1063/1.1666274}{\nolinkurl{10.1063/1.1666274}}.

\end{thebibliography}
\end{document}